\documentclass[11pt,twoside,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm,txfonts,indentfirst}
\usepackage[textwidth=15cm,textheight=24cm,centering,headheight=14pt,headsep=17pt]{geometry}
\usepackage{microtype}
\usepackage[hyperfootnotes=false]{hyperref}
\hypersetup{colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue,linktoc=all,
pdftitle={Additive energy on spheres and restriction to affine pieces of semialgebraic sets},
pdfauthor={}}
\allowdisplaybreaks[2]
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}

\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\E}{\mathcal E}
\newcommand{\F}{\mathcal F}
\newcommand{\ep}{\varepsilon}
\newcommand{\Int}{\operatorname{int}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\aff}{\mathrm{aff}}
\newcommand{\cK}{\mathcal K}
\title{\bfseries\LARGE Additive energy on spheres and restriction to affine pieces of semialgebraic sets}
\author{Ziming Wang\thanks{E-mail: \texttt{Zimingwang@bupt.edu.cn}.}}
\date{}
\begin{document}
\maketitle
\begingroup
\renewcommand{\thefootnote}{}
\footnotetext{2020 \textit{Mathematics Subject Classification}. Primary 11B30.
Secondary 42B05, 52C10, 14P10.\endgraf
\textit{Key words and phrases.} Additive energy, discrete Fourier restriction, sphere,
semialgebraic set, polynomial partitioning, affine subspace.}
\endgroup
\begin{abstract}
For $d\ge3$, we bound the additive energy of $N$ points on $S^d$ by
$C_d N^{3-2/d}(\log(2+N))^{A_d}$. This gives the spherical estimate proposed by
Bourgain and Demeter \cite[p.~361, (17)]{BD} without a separation hypothesis.
On semialgebraic sets of bounded complexity and dimension at most $k$, $k\ge2$, the
discrete $\ell^p$ to $L^4$ extension norm is controlled by its restrictions to
relatively open affine pieces whenever $1\le p<4k/(3k-2)$. No larger open range
is possible in general. For individual coefficients we give fourth moment bounds
in terms of the energies on disjoint subsets of these pieces.
\end{abstract}
\tableofcontents

\section{Introduction}\label{sec:intro}
\subsection{Background and motivation}
The additive energy of a nonempty finite set $X\subset\R^m$ is
\begin{equation}\label{eq:energy}
E(X)=\#\{(a,b,c,d)\in X^4:a+b=c+d\}.
\end{equation}
The diagonal solutions contribute $2|X|^2-|X|$. At the other extreme, an arithmetic
progression of length $N$ has energy $(2N^3+N)/3$. We study how the geometry of a
set supporting $X$ and the distribution of the points along its affine subspaces
affect \eqref{eq:energy}.

Write $S^d=\{x\in\R^{d+1}:|x|=1\}$. Bourgain and Demeter
\cite[Section~2.4, Question~2.12]{BD} asked whether $E(X)\lesssim_\ep |X|^{2+\ep}$
for every finite $X\subset S^2$. Immediately after that question they proposed
\begin{equation}\label{eq:BD}
E(X)\lesssim_{d,\ep}|X|^{3-2/d+\ep},\quad d\ge3,
\end{equation}
for both the sphere and the elliptic paraboloid of dimension $d$. Their ambient
dimension is $n=d+1$, so the exponent in \cite[(17)]{BD} is
$(3n-5)/(n-1)=3-2/d$. Their decoupling theorem gives \eqref{eq:BD} on a bounded
patch for points separated at scale $|X|^{-1/d}$. At fixed cardinality the minimum
spacing of an arbitrary set can be as small as one wishes.

Mudgal \cite{Mudgal} studied lattice points on spheres and obtained estimates for
arbitrary subsets of $S^2$ in Section~8 of that paper. Jing and Wu
\cite[Theorem~1.1]{JW} proved that for an irreducible polynomial $F$ of degree at
least two in three real variables and $X\subset Z(F)$,
$$
E(X)\lesssim_{\deg F,\ep} \Lambda_F(X)|X|^{2+\ep},
$$
where $\Lambda_F(X)$ is the maximum of $1$ and the occupancies of the lines
contained in $Z(F)$. This settles the question for $S^2$. For elliptic paraboloids
of dimension $d\ge3$, Hu \cite[Theorem~1.1]{HP} gives a fourth moment bound with
a polylogarithmic loss and no loss for $d=3$. Lifting points of $S^d$ by
$x\mapsto(x,|x|^2)=(x,1)$ preserves their energy, but the resulting paraboloid
has dimension $d+1$. This gives the larger exponent $3-2/(d+1)$.

For an admissible irreducible algebraic variety $V$ of dimension $j\ge1$, write
$\sigma(V)$ for the generic fiber dimension of the difference map on the
complexification. Hu \cite[Theorem~1.1]{HV} proved, for
$\max(2,1+2\sigma(V)/j)\le a<3$, a bound of the form
$$
E(X)\lesssim\Lambda_{a,R_0}(X;V)^{3-a}|X|^{a+\ep}.
$$
The parameter in \cite[(2.11), (3.1)]{HV} tests subvarieties up to a degree cutoff
$R_0$, including their exceptional translate intersections. The generic dimension
can lead to a better exponent than \eqref{eq:BD} in higher codimension.

Even on a sphere an exceptional intersection can contain all the points. Let
$C=2^{-1/2}S^1$ and $W=C\times C\subset S^3$. This is an irreducible surface of
degree four. Over $\C$ each factor is isomorphic to $\C^\times$, and the two
homogenized circle equations meet at infinity in dimension one, so there is no
surface component at infinity. Since $W-W$ has interior in $\R^4$, $\sigma(W)=0$.
For distinct nonantipodal $u,v\in C$ the translate by $t=(u-v,0)$ meets $W$ in
a set containing $\{u\}\times C$. The bounded set $W$ is not invariant under $t$.
If all $N$ points lie on this circle, then $\Lambda_{7/3,R_0}(X;S^3)=N$ for
$R_0\ge4$, although $S^3$ contains no line.

We use the two crossing counts of Jing and Wu \cite[Section~3]{JW} and
Hu's higher-dimensional recurrence \cite[Proposition~3.2]{HV}.
For $S^3$ the estimate with an $\ep$ loss can be deduced from several
results in \cite{HV}, as detailed in Section~\ref{sub:comparison}.
For a uniform exponent in terms of dimension, we use the bound
$\dim(V\cap(V+t))\le j-1$ for a $j$-dimensional Nash cell $V$
whenever $t$ does not stabilize the real Zariski closure of $V$.
For the remaining translations we retain the energies of the individual
affine fibers. A polynomial partition can balance a sum of fractional powers
of these energies even when the maximizing collection of fibers changes from
one cell to the next.

Hu \cite[Proposition~5.1]{HV} also passes from hereditary cardinality
bounds to weighted inequalities with a small power loss. Here the weights
enter the partition itself. For instance, the estimates below allow every
occupied line of a cylinder to contain many points, provided the pair sums
on each line have bounded multiplicity. Section~\ref{sub:fibers} gives two
examples in which replacing energies by maximum occupancies loses a power
of the cardinality.

\subsection{Main results}
\begin{theorem}\label{thm:sphere}
Let $d\ge3$, $X\subset S^d$ and $N=|X|\ge1$. Then
\begin{equation}\label{eq:sphere}
E(X)\le C_d N^{3-2/d}(\log(2+N))^{A_d}.
\end{equation}
The constants are independent of the distances between the points of $X$.
\end{theorem}

For complex coefficients $w$ on $X$ define
$$
\E_X(w)=\sum_{\substack{a,b,c,d\in X\\ a+b=c+d}} w_a w_b\overline{w_c w_d}.
$$
We write $\E_A(w)$ for the energy of the restriction to $A\subset X$. Expanding
the fourth power and averaging each character gives
\begin{equation}\label{eq:mean}
\E_X(w)=\lim_{T\to\infty}\frac1{(2T)^m}\int_{[-T,T]^m}
\left|\sum_{x\in X}w_x e^{2\pi i x\cdot \xi}\right|^4\,d\xi.
\end{equation}
Thus the fourth power of the discrete extension norm is
$$
\cK_p(X)=\sup_{w\ne0}\frac{\E_X(w)}{\|w\|_{\ell^p(X)}^4}.
$$

A semialgebraic set $S\subset\R^m$ has complexity at most $B$ if it is given by
a Boolean combination of sign conditions on at most $B$ polynomials of degree
at most $B$, with arbitrary real coefficients. Throughout, $B\ge2$, $1\le k\le m$, $S$ has complexity at most $B$,
$\dim S\le k$ in real dimension, and $X\subset S$ has $N\ge1$ points.

\begin{definition}\label{def:flat}
Let $\F_S(X)$ consist of all singletons in $X$ and all nonempty subsets
$A\subset X$ for which some positive-dimensional affine subspace $F$ satisfies
$$
A\subset \Int_F(S\cap F).
$$
The interior is taken in $F$. Define
$$
\cK_p^{\aff}(X;S)=\max_{A\in\F_S(X)}\cK_p(A),\quad
L_S(X)=\max_{A\in\F_S(X)}|A|.
$$
\end{definition}

If $S$ contains no nonconstant line segment, this family consists of singletons.
If $S$ is algebraic, a nonempty relative interior forces $F\subset S$, since
each defining polynomial then vanishes on an open subset of $F$.
For a general $S$ only points in the relative interior are counted. For example,
no boundary point of a closed Euclidean ball belongs to the relative interior
of its intersection with a positive-dimensional affine subspace.

\begin{theorem}[Testing on affine pieces]\label{thm:test}
Let $k\ge2$, $s_k=3-2/k$ and $p_k=4/s_k$. For $1\le p<p_k$ we have
\begin{equation}\label{eq:testing}
\cK_p^{\aff}(X;S)\le\cK_p(X)\le C_{m,k,p,B}\cK_p^{\aff}(X;S).
\end{equation}
At $p=p_k$ one has
\begin{equation}\label{eq:endtest}
\cK_{p_k}(X)\le
\exp\left(C_{m,k}\sqrt{\log(2B)\log(2BN)}\right)\cK_{p_k}^{\aff}(X;S).
\end{equation}
For each $k\ge2$ the upper bound in \eqref{eq:testing} with a constant independent
of $N$ fails for every $p>p_k$ on the elliptic paraboloid in $\R^{k+1}$.
\end{theorem}

For an individual sequence we use disjoint sets to measure the contribution
of many affine pieces at once.
\begin{definition}\label{def:packing}
For $2\le s\le3$ define
\begin{equation}\label{eq:packing}
Q_s(w;S)=\max_{\mathcal A}\sum_{A\in\mathcal A}\E_A(|w|)^{1/s},
\quad H_s(w;S)=Q_s(w;S)^s,
\end{equation}
where $\mathcal A$ ranges over families of pairwise disjoint members of
$\F_S(X)$. The underlying affine subspaces may intersect.
We suppress $S$ and $w$ when they are fixed.
\end{definition}

In particular, $H_3=\|w\|_{4/3}^4$ and $H_2\ge\|w\|_2^4$.
If $S$ contains no segment, then $H_2=\|w\|_2^4$.

\begin{theorem}[Weighted energy]\label{thm:weighted}
Let $w\ne0$ be supported on $X\subset S$ under the standing assumptions.
\begin{enumerate}
\item If $\dim S\le1$, then $\E_X(w)\le C_m B^{C_m} H_2$.
\item If $k\ge2$ and $s_k<s\le3$, then
\begin{equation}\label{eq:strict}
\E_X(w)\le (2B)^{C_{m,k}/(s-s_k)} H_s.
\end{equation}
At $s=s_k$ one has
\begin{equation}\label{eq:critical}
\E_X(w)\le H_{s_k}
\exp\left(C_{m,k}\sqrt{\log(2B)\log(2B H_3/H_{s_k})}\right).
\end{equation}
\item If $k\ge3$ and $2\le r<s_k$, set $R_r=(H_3/H_r)^{1/(3-r)}$. Then
\begin{equation}\label{eq:profile}
\E_X(w)\le C H_3 R_r^{-2/k}(\log(2+R_r))^A,
\end{equation}
where $C,A$ depend only on $m,k,B,r$. In particular, at $r=2$,
$$
\E_X(w)\lesssim_{m,k,B} H_2^{2/k}H_3^{1-2/k}(\log(2+H_3/H_2))^A.
$$
\end{enumerate}
\end{theorem}

The two estimates at and near $s_k$ make different use of the affine pieces.
Formula \eqref{eq:critical} depends on $H_{s_k}$ itself. Formula
\eqref{eq:profile} uses the larger interpolation bound for $H_{s_k}$ between
$H_r$ and $H_3$ and reduces the loss to a power of a logarithm.
It does not give a
uniform endpoint constant in \eqref{eq:endtest}.

\begin{corollary}\label{cor:old}
Suppose $L_S(X)\le L\le N$. For $\dim S\le1$,
$E(X)\lesssim_m B^{C_m}LN^2$. For $k\ge2$ and every $\ep>0$,
\begin{equation}\label{eq:power}
E(X)\lesssim_{m,k,\ep} B^{C_{m,k,\ep}}L^{2/k}N^{3-2/k}(N/L)^\ep.
\end{equation}
If $k\ge3$, then for every complex $w$,
\begin{equation}\label{eq:oldw}
\E_X(w)\lesssim_{m,k,B} L^{2/k}N^{1-2/k}
(\log(2+N/L))^A\|w\|_2^4.
\end{equation}
\end{corollary}

If $S\subset Z$ for a real algebraic set $Z$, one may take $L$ equal to the
maximum of $1$ and $|X\cap F|$ over all positive-dimensional affine subspaces
$F\subset Z$. The constants do not depend on equations for $Z$.
Taking $w=1$ and $S=S^d$ in \eqref{eq:oldw} gives Theorem~\ref{thm:sphere}.

\subsection{Organization}
Section~\ref{sec:balance} gives the inequalities for $H_s$ and a polynomial
partition for superadditive functions. Section~\ref{sec:geometry} establishes
the geometric estimates and the weighted recurrence. Section~\ref{sec:test}
proves the testing theorem. In Section~\ref{sec:log} we balance two quantities
simultaneously to prove \eqref{eq:profile}. Section~\ref{sec:applications}
contains consequences and examples.

\subsection{Notation}
We use the following conventions.
\begin{itemize}
\item All discrete sums use counting measure. We extend weights by zero and
write $\|w\|_p$ for the corresponding $\ell^p$ norm.
\item We write $U\lesssim V$ if $U\le CV$ with $C$ independent of the weights,
cardinalities and partition degrees. Subscripts indicate additional dependence.
We write $U\sim V$ for bounds in both directions.
\item The expression $B^{O_m(1)}$ denotes a bound $C_m B^{c_m}$.
All logarithms are natural. We write $Z(q)$ for the real zero set of $q$.
\end{itemize}

\section{Balancing the energies of disjoint pieces}\label{sec:balance}
\subsection{Inequalities for the packing sums}
For a nonnegative weight $f$ on $X$, write $f_A=f1_A$ and
$Q_s(A)=Q_s(f_A;S)$, with $Q_s(\varnothing)=0$. Zero weights may be discarded, since every nonempty
subset of a member of $\F_S(X)$ is again a member. The maximum in
\eqref{eq:packing} involves only finitely many families, regardless of the
number of possible affine subspaces. For disjoint $A_i\subset X$ we have
\begin{equation}\label{eq:super}
\sum_i Q_s(A_i)\le Q_s\left(\bigcup_i A_i\right).
\end{equation}
Indeed, on each $A_i$ we intersect every member of a maximizing family
with $A_i$ and discard the empty intersections. This preserves its value,
and the union of these families is admissible on the right.
Also $Q_s$ is monotone under restriction of the weight or of the supporting
semialgebraic set. In the latter case this follows from monotonicity of relative
interior for each fixed $F$.

\begin{lemma}\label{lem:interpolation}
For $2\le s\le3$ we have
\begin{equation}\label{eq:K}
\|w\|_{4/s}^4\le H_s\le \cK_{4/s}^{\aff}(X;S)\|w\|_{4/s}^4,\quad
H_3=\|w\|_{4/3}^4.
\end{equation}
For $2\le a<b\le3$ and $s=(1-\theta)a+\theta b$, $0\le\theta\le1$,
\begin{equation}\label{eq:interp}
H_a\le H_s\le H_a^{1-\theta}H_b^\theta.
\end{equation}
In particular $1\le R_r\le|\supp w|$ for $2\le r<3$ and $w\ne0$.
\end{lemma}

\begin{proof}
Singletons give the lower bound in \eqref{eq:K}. On each $A$ the definition
of the testing constant bounds $\E_A(|w|)^{1/s}$ by
$(\cK_{4/s}^{\aff}(X;S))^{1/s}\sum_{x\in A}|w_x|^{4/s}$. Sum this over the
disjoint family. At $s=3$, Young's convolution inequality gives
$$
\E_X(w)=\|w*w\|_2^2\le\|w\|_{4/3}^4,
$$
so the testing constant is one. For any fixed family set $e_A=\E_A(|w|)$.
Then $(\sum e_A^{1/s})^s$ is increasing in $s$ by monotonicity of the
power sums with reciprocal exponents, or by normalizing $\sum e_A^{1/a}=1$.
For the upper bound apply H\"older's inequality to
$$
e_A^{1/s}=(e_A^{1/a})^{(1-\theta)a/s}(e_A^{1/b})^{\theta b/s}.
$$
Taking the maximum gives \eqref{eq:interp}. Finally,
$\|w\|_{4/3}^4\le|\supp w|^{3-r}\|w\|_{4/r}^4$.
\end{proof}

By \eqref{eq:mean}, for a partition $X=\bigsqcup X_i$ we have
\begin{equation}\label{eq:triangle}
\E_X(w)^{1/4}\le\sum_i\E_{X_i}(w)^{1/4},
\end{equation}
by applying Minkowski's inequality before passing to the limit.
The expansion of the energy also gives $\E_X(w)\le\E_X(|w|)$.
In the proofs of the upper bounds we therefore take $f=|w|$.

\subsection{A partition for superadditive functions}
The following finite form of polynomial partitioning will be used both for
$Q_s$ alone and for $Q_r,Q_3$ together. Its proof follows the successive
bisections of Guth and Katz \cite{GK} and the Borsuk--Ulam argument in
Guth \cite[Section~1]{Guth}. The functions to be bisected need not be measures.
For instance, on two distinct points of a line in $S$, with unit weights,
$Q_2$ has value $\sqrt6$, whereas its values on the singletons sum to two.

\begin{lemma}\label{lem:partition}
Let $P$ be a finite subset of $\R^j$, $j\ge1$, and let $u_1,u_2$ be nonnegative
functions on its subsets, vanishing on the empty set and superadditive on
disjoint sets. For each integer $D\ge2$ there is a nonzero real polynomial $q$
of degree at most $D$ such that every connected component $U$ of
$\R^j\setminus Z(q)$ satisfies
$$
u_i(P\cap U)\le c_jD^{-j}u_i(P),\quad i=1,2.
$$
\end{lemma}

\begin{proof}
First consider $h$ subsets $P_\nu\subset P$. Choose a polynomial space of degree
at most $d$ with $\binom{d+j}{j}\ge2h+1$, and give its coefficient vectors the
Euclidean norm. We seek one polynomial bisecting both functions on every $P_\nu$.

For $\rho>0$ and a unit coefficient vector defining a polynomial $g$, assign each
point $x$ independently to the plus set with probability
$$
\chi_\rho(g(x))=\max\{0,\min\{1,(1+g(x)/\rho)/2\}\}
$$
and to the minus set otherwise. Denote the corresponding subsets of $P_\nu$
by $P_\nu^+$ and $P_\nu^-$. Each of the $2h$ coordinates
$$
\mathbb E\left[u_i(P_\nu^+)-u_i(P_\nu^-)\right],\quad
1\le\nu\le h,\quad i=1,2,
$$
is continuous as a finite sum of products of probabilities. Replacing $g$ by
$-g$ interchanges the two laws. By the Borsuk--Ulam theorem this odd map
has a zero, since the coefficient sphere has dimension at least $2h$.
At a zero, superadditivity gives
$\mathbb E u_i(P_\nu^\pm)\le u_i(P_\nu)/2$.

Take a sequence $\rho\downarrow0$ along which the chosen coefficient vectors
converge to a unit vector defining $g_0$. All points with $g_0(x)>0$ are
assigned to the plus set with probability one for sufficiently small $\rho$.
The functions are monotone by nonnegativity and superadditivity, so the subset
of $P_\nu$ on which $g_0>0$ has value at most $u_i(P_\nu)/2$.
The same holds for $g_0<0$. Points on $Z(g_0)$ require no assignment.

Starting with $P$, bisect the surviving strict sign classes at each stage.
At stage $\ell+1$ there are at most $2^\ell$ such classes, so degree
$O_j(2^{\ell/j})$ suffices. The product of the polynomials from $b$ stages
has degree at most $C_j2^{b/j}$. Choose the largest $b$ allowed by this
upper bound and $D$, using the constant polynomial for bounded $D$ if needed.
Then $2^{-b}\lesssim_j D^{-j}$. Each component of the complement of the
product zero set lies in a single sign class, as required.
\end{proof}

\section{Geometry and the energy recurrence}\label{sec:geometry}
\subsection{Cells and translate intersections}
A Nash cell below is a connected semialgebraic real analytic submanifold.
We record the two quantitative facts about such sets that enter the proof.

\begin{lemma}\label{lem:geometry}
Let $U\subset\R^m$ have complexity at most $B$ and dimension at most $l$.
\begin{enumerate}
\item The set $U$ is a disjoint union of at most $B^{O_m(1)}$ Nash cells
of complexity at most $B^{O_m(1)}$, with constant signs for all the defining
polynomials on each cell. In particular, if $l=0$, then $|U|\le B^{O_m(1)}$.
\item Let $\pi_1,\pi_2:\R^m\to\R^j$ be affine maps and $q$ a nonzero
polynomial of degree at most $D$, $D\ge1$. The number of ordered pairs of
components of $\R^j\setminus Z(q)$ containing $\pi_1 z,\pi_2 z$, respectively,
for some $z\in U$, is at most $B^{O_m(1)}D^l$.
\end{enumerate}
\end{lemma}

\begin{proof}
Fix a family of at most $B$ defining polynomials of degree at most $B$.
At each stage of cylindrical decomposition, before projecting from
$\R^i$ to $\R^{i-1}$, close the current family under all nonzero
derivatives in the last variable. Include the projection polynomials
of this enlarged family at the next stage. We use the full projection,
including the data for possible drops of degree under specialization.
By \cite[Theorem~2.19 and Corollary~3.4]{Coste}, the joint sign conditions
of these families describe the individual cells, including the open bands.

For clarity, if the current family has $a$ members of degree at most $d$,
there are at most $a(d+1)$ members after differentiation and at most
$a(d+1)^2$ candidates when all truncations are included. The projection
uses coefficients and principal subresultant coefficients of pairs of
these polynomials. There are $O((a+1)^2(d+1)^5)$ such polynomials, each of
degree $O((d+1)^2)$, by the determinant description of subresultants.
Above any base cell there are at most $a(d+1)d$ distinct real root
sections, and at most one more band than there are sections.
Iterating through the fixed number $m$ of coordinates gives
$B^{O_m(1)}$ cells, each of complexity $B^{O_m(1)}$
\cite[Chapter~11]{BPR}.

On any root section choose a polynomial whose specialization is
nonzero and has this root at one base point. The coefficient signs
fix its effective degree throughout the base cell, and sign invariance
on the section fixes the multiplicity $h$ of this root. The derivative
of order $h-1$ in the last variable has a simple root there.
In analytic coordinates on the base cell, the implicit function
theorem and continuity of the section show that it is analytic.
Each band is an open subset of the product of its base cell with $\R$.
Induction gives the connected Nash cells in (i). A zero-dimensional
cell is a point.

For (ii) it suffices to find a real algebraic set $V\supset U$ with
$\dim V\le l$ and defining degrees $B^{O_m(1)}$. We may assume $U\ne\varnothing$.
If $l=m$, take $V=\R^m$. Otherwise project $U$ onto every set $I$ of $l+1$
coordinates. Each projection has empty interior. Since the number of variables is
bounded in terms of $m$, quantifier elimination
\cite[Chapter~14]{BPR} (see also \cite[Section~2]{Basu})
gives a sign description involving at most
$B^{O_m(1)}$ polynomials of degrees at most $B^{O_m(1)}$.
The product $P_I$ of
the nonzero polynomials in that description vanishes on the projection.
Indeed, at a point where none vanish, all signs persist on a neighborhood.
The common zero set of the pullbacks of the $P_I$ contains $U$ and has
dimension at most $l$, since no projection onto $l+1$ coordinates has
interior. Here we used the coordinate projection characterization of
semialgebraic dimension.

Cut $V$ by $P(z)=q(\pi_1 z)q(\pi_2 z)$. If $P$ vanishes on $V$ there
are no such pairs. Otherwise, for $l'=\dim V$ and defining degree bound
$d_0\ge1$, the sign-condition estimate of Barone and Basu
\cite[Theorem~1.1]{BB} bounds the number of components of $V\setminus Z(P)$ by
$$
C_m d_0^{m-l'}\max(2D,2d_0)^{l'}\le B^{O_m(1)}D^l.
$$
The two images of each connected component are connected and avoid $Z(q)$,
so the ordered pair of labels is constant there.
\end{proof}

Fox, Kwan and Spink \cite{FKS} decomposed definable sets containing no
line segment into pieces whose nontrivial translates meet in lower dimension.
We need a statement which also identifies the affine pieces when the
dimension fails to decrease.

\begin{lemma}\label{lem:stabilizer}
Let $V\subset S$ be a Nash cell of dimension $j\ge1$ on which all defining
polynomials of $S$ have constant signs. Write $W$ for its real Zariski closure
and $T=\{t\in\R^m:W+t=W\}$. Then $T$ is a vector subspace and
\begin{equation}\label{eq:drop}
\dim(V\cap(V+t))\le j-1\quad(t\notin T).
\end{equation}
If $T\ne\{0\}$, then each $x\in V$ belongs to
$\Int_{x+T}(S\cap(x+T))$.
\end{lemma}

\begin{proof}
The stabilizer is an additive group. If $t\in T$, $z\in W$ and $P$ vanishes
on $W$, the polynomial $P(z+\lambda t)$ vanishes for every integer $\lambda$,
hence for all real $\lambda$. Using both signs gives $W+\lambda t=W$.

If the intersection in \eqref{eq:drop} has dimension $j$, it contains a
nonempty relatively open subset of $V$. For every polynomial $P$ vanishing on
$V$, the function $P(\cdot-t)$ vanishes on that open subset and hence on all
of $V$ by analytic continuation.
Thus translation of the argument by $-t$ maps the ideal $I(V)$
into itself. Iterating this inclusion shows that
$P(\cdot-nt)\in I(V)$ for every integer $n\ge0$.
Thus $P(z+\lambda t)=0$ for every $z\in V$ and every real
$\lambda$. For each $\lambda$ this is a polynomial identity on $V$, so it
holds on $W$ by definition of the closure. This gives $t\in T$.

For $x\in V$, each defining polynomial of $S$ which vanishes at $x$ vanishes
on $V$ by sign invariance, hence also on $W$ and $x+T$. All other signs
persist near $x$. The defining Boolean combination therefore holds on a
neighborhood of $x$ in $x+T$.
\end{proof}

\subsection{Two crossing counts with weights}
For nonnegative finitely supported functions define
$$
r_{f,g}(t)=\sum_x f(x)g(x-t),\quad r_f=r_{f,f}.
$$
Expanding and exchanging the two differences of a quadruple gives
\begin{equation}\label{eq:switch}
\sum_t r_{f,g}(t)^2=\sum_t r_f(t)r_g(t),\quad
\sum_t r_f(t)^2=\E_X(f)
\end{equation}
when $f$ is supported on $X$. Indeed, the two representations
$x-y=x'-y'$ have $x-x'=y-y'$, and the weights are unchanged.

For $X\subset V$ as in Lemma~\ref{lem:stabilizer}, write $X_\nu$ for its
nonempty intersections with the cosets of $T$. Each $X_\nu$ belongs to
$\F_S(X)$, including when $T=\{0\}$. For $t\in T$ every pair with that
difference lies in one coset. The triangle inequality in $\ell^2(T)$ gives
\begin{equation}\label{eq:exception}
\left(\sum_{t\in T} r_f(t)^2\right)^{1/2}
\le\sum_\nu\E_{X_\nu}(f)^{1/2}\le Q_2(f;S).
\end{equation}
This estimate is valid for every restriction of $f$ with the same right-hand side.

\begin{proposition}\label{prop:cell}
Suppose $X\subset V$ as above, $j\ge2$, and $V$ has complexity at most $B$.
Fix a nonnegative weight $f$ on $X$. For $D\ge2$ an integer and either one or two indices $s\in[2,3]$, there is a
partition $X=X_0\sqcup Y$, $Y=\bigsqcup_i X_i$, with the following properties.
The boundary set $X_0$ is supported on a semialgebraic subset $S_0\subset V$
of dimension at most $j-1$ and complexity at most $C_m(B+D)$.
There are at most $C_mD^j$ nonempty cells and, for each chosen index,
\begin{equation}\label{eq:balance}
Q_s(X_i)\le c_m D^{-j}Q_s(X).
\end{equation}
Furthermore,
\begin{equation}\label{eq:rec}
\E_Y(f)\le C_m B^{c_m}
\left(D^{j-1}H_2+D^{2j-2}\sum_i\E_{X_i}(f)\right).
\end{equation}
\end{proposition}

\begin{proof}
Choose a linear projection $\pi:\R^m\to\R^j$ injective on $X$ and of rank $j$
on one tangent space of $V$. The latter condition defines a nonempty open set
of maps and injectivity excludes finitely many proper linear subspaces.
Apply Lemma~\ref{lem:partition} to $\pi(X)$ with the functions transported
by the bijection from $X$, using \eqref{eq:super}. If only one index is
specified, repeat it. For the resulting polynomial $q$, pull back the
components $U_i$ of $\R^j\setminus Z(q)$ to define $X_i=X\cap\pi^{-1}(U_i)$.
The component count follows from \cite[Theorem~1.1]{BB} in $\R^j$.
Since $\pi(V)$ contains an open set, $q\circ\pi$ does not vanish identically
on $V$. Its zero set $S_0$ in $V$ has dimension at most $j-1$ by analyticity
and connectedness. Take $X_0=X\cap S_0$.

For $t\notin T$, the set $V\cap(V+t)$ has dimension at most $j-1$ and
complexity at most $2B$. Apply Lemma~\ref{lem:geometry}(ii) to this set
with the maps $z\mapsto\pi z$ and $z\mapsto\pi(z-t)$. Thus, writing
$f_i=f_{X_i}$, at most $K=C_m B^{c_m}D^{j-1}$ ordered pairs $(i,h)$
satisfy $r_{f_i,f_h}(t)>0$. Enlarge $K$ if necessary to have $K\ge1$.
By \eqref{eq:exception}, Cauchy--Schwarz and \eqref{eq:switch},
$$
\begin{aligned}
\E_Y(f)&\le H_2+K\sum_{i,h}\sum_t r_{f_i,f_h}(t)^2\\
&= H_2+K\sum_u\left(\sum_i r_{f_i}(u)\right)^2.
\end{aligned}
$$
For $u\in T$ the inner sum is bounded by $r_f(u)$, giving a contribution
at most $H_2$ before multiplication by $K$. For $u\notin T$ at most $K$
diagonal pairs occur, so a second Cauchy--Schwarz bounds the remaining sum
by $K\sum_i\E_{X_i}(f)$. This proves \eqref{eq:rec}.
\end{proof}

\subsection{Comparison with the unweighted recurrence}\label{sub:comparison}
For $S^3$ the top-dimensional recurrence already follows from
\cite[Proposition~3.2]{HV}. Every nonzero translate meets the sphere in an
affine hyperplane section, since $|z|=|z-t|=1$ implies $2z\cdot t=|t|^2$.
The generic fiber dimension is two and the only stabilizing translation is zero.
For fixed $D$, the partition boundary on $S^3$ is covered by $O_D(1)$ algebraic
pieces of dimension at most two and bounded degree, none containing a line.
The decomposition in \cite[Section~2.2]{HV} and Lemmas~4.3 and~4.4 there
give $E(X_0)\lesssim_{D,\eta}N^{2+\eta}$ using \eqref{eq:triangle}.
Taking $0<\eta<1/3$, the induction for $N^{7/3+\ep}$ closes because the
cell coefficient is $O(D^{4-3(7/3+\ep-1)})=O(D^{-3\ep})$.
For a logarithmic loss we will need quantitative dependence on the degree
of the boundary. For the testing estimate we also need the freedom to
balance the quantities in \eqref{eq:packing}.

\section{Testing on affine pieces}\label{sec:test}
\subsection{The power estimate}
We prove parts (i) and (ii) of Theorem~\ref{thm:weighted}. All estimates are for
nonnegative weights, and zero weights can be deleted. If the support lies in
a set of dimension zero and complexity $B$, Lemma~\ref{lem:geometry} gives
$N\le B^{O_m(1)}$. Hence
$$
\E_X(f)\le\|f\|_{4/3}^4\le N\|f\|_2^4\le B^{O_m(1)}H_2.
$$
On a one-dimensional Nash cell $V$ as in Lemma~\ref{lem:stabilizer}, each
$t\notin T$ has at most $B^{O_m(1)}$ representations as a difference,
by \eqref{eq:drop} and the dimension zero bound applied to $V\cap(V+t)$.
Here $B$ can be taken to be a complexity bound for $V$.
Consequently
$$
\sum_{t\notin T} r_f(t)^2
\le B^{O_m(1)}\sum_{x,y} f(x)^2 f(y)^2
\le B^{O_m(1)} H_2.
$$
The other differences satisfy \eqref{eq:exception}. Decomposing $S$ by
Lemma~\ref{lem:geometry}(i) and using \eqref{eq:triangle} proves part (i).
In this step there are only $B^{O_m(1)}$ summands and each has complexity
$B^{O_m(1)}$, so even taking fourth powers costs only a fixed power of $B$.

For $k\ge2$ we argue by induction on $k$, proving \eqref{eq:strict} uniformly
for $s_k<s\le3$. Write $\tau=s-s_k$. First work on a single $k$-dimensional
cell $V$ of complexity at most $B$, with the signs of the defining polynomials
of $S$ constant on $V$. We use $Q_s$ relative to the original $S$ for all
subsets on this cell. The estimate on $V$ depends on the complexity of $V$
and only uses sign invariance for $S$.

We seek a bound $K H_s$ by induction on the number of points with positive
weight. The one-point bound holds for $K\ge1$. Apply Proposition~\ref{prop:cell}
with the single index $s$. Choose $D$ so that $c_mD^{-k}<1$ in
\eqref{eq:balance}. Each nonempty $X_i$ then has strictly smaller cardinality
since $Q_s(X)>0$. The induction hypothesis on the same $V$, followed by
\eqref{eq:super}, gives
\begin{equation}\label{eq:powercells}
\begin{aligned}
D^{2k-2}\sum_i\E_{X_i}(f)
&\le K D^{2k-2}(c_mD^{-k} Q_s(X))^{s-1}\sum_i Q_s(X_i)\\
&\le C_m K D^{-k\tau} H_s .
\end{aligned}
\end{equation}
We used $2k-2-k(s_k-1)=0$. By \eqref{eq:interp}, $H_2\le H_s$.
Thus for a constant $C_0$ depending only on $m,k$,
$$
\E_Y(f)\le C_0 B^{C_0}(D^{k-1}+K D^{-k\tau})H_s.
$$

On the boundary we have
\begin{equation}\label{eq:powerwall}
\E_{X_0}(f)\le C_1(B+D)^{C_1}H_s
\end{equation}
with $C_1$ independent of $\tau$. Indeed, if $k=2$, use part (i) and
$H_2\le H_s$. If $k\ge3$, apply \eqref{eq:strict} in dimension $k-1$,
where $s-s_{k-1}\ge2/(k(k-1))$. The local quantity for $X_0$ relative
to $S_0$ is at most the corresponding quantity for $X$ relative to $S$,
since $S_0\subset S$.

Take $D=\lceil(2B)^{C_2/\tau}\rceil$ with $C_2$ large enough to ensure
both $c_mD^{-k}<1$ and $C_0B^{C_0}D^{-k\tau}\le1/32$.
Since $(u+v)^4\le8(u^4+v^4)$ for $u,v\ge0$, \eqref{eq:triangle} bounds
$\E_X(f)/H_s$ by
$$
K/4+8C_0 B^{C_0}D^{k-1}+8C_1(B+D)^{C_1}.
$$
We can choose $1\le K\le(2B)^{C_3/\tau}$ to make this at most $K$.
The cell induction is complete. Finally decompose $S$ into the cells
from Lemma~\ref{lem:geometry}(i). Use the cell estimate in dimension $k$
and the lower-dimensional estimates on the remaining cells. The argument
for \eqref{eq:powerwall} bounds the latter uniformly in $\tau$.
A polynomial increase of $B$ and a polynomial number of summands in
\eqref{eq:triangle} only enlarge the constant in the exponent of
\eqref{eq:strict}.

\subsection{The critical exponent and the testing constants}
Set $b=\log(2B)$, $u=\log(H_3/H_{s_k})$ and $h=3-s_k=2/k$.
For $0<t\le h$, \eqref{eq:strict} and \eqref{eq:interp} give
$$
\E_X(f)\le H_{s_k}\exp(C_{m,k} b/t+tu/h).
$$
Choose $t=h\sqrt{b/(b+u)}$. The exponent is at most
$C'_{m,k}\sqrt{b(b+u)}$, which gives \eqref{eq:critical}.

\begin{proof}[Proof of Theorem~\ref{thm:test}]
The lower bound follows by extending functions by zero. For $p\le4/3$,
Young's inequality and $\|w\|_{4/3}\le\|w\|_p$ give $\cK_p(X)=1$.
For $4/3<p<p_k$, apply \eqref{eq:strict} with $s=4/p$ and use
\eqref{eq:K}. At $p=p_k$ use \eqref{eq:critical} and
$H_3/H_{s_k}\le N^{3-s_k}\le N$. The failure for $p>p_k$ follows from
the grid in Section~\ref{sub:sharp}.
\end{proof}

For $s_k<s\le3$ and $2\le r<s$, interpolation gives
\begin{equation}\label{eq:intermediate}
\E_X(f)\le(2B)^{C_{m,k}/(s-s_k)} H_3 R_r^{-(3-s)}.
\end{equation}
This is \eqref{eq:strict} interpolated by \eqref{eq:interp}, since
$H_s\le H_r^{(3-s)/(3-r)}H_3^{(s-r)/(3-r)}$.
In the next section we use \eqref{eq:strict} in dimension $k-1$
at a fixed exponent $s'>\max(r,s_{k-1})$, together with
interpolation between $H_r$ and $H_3$. The dependence on the
complexity of the boundary is then polynomial.

\section{The logarithmic estimate}\label{sec:log}
\subsection{Simultaneous bounds and the partition boundary}
Fix $k\ge3$ and $2\le r<s_k$. We prove part (iii) of
Theorem~\ref{thm:weighted} in a form with two independent upper bounds.
Suppose $U,V_*>0$ satisfy
$$
Q_3(X)\le U,\quad Q_r(X)\le V_*,\quad
R=\left(\frac{U^3}{V_*^r}\right)^{1/(3-r)}.
$$
We will show
\begin{equation}\label{eq:budget}
\E_X(f)\le K U^3 R^{-2/k}(\log(2+R))^A
\end{equation}
for all such bounds, including $R<1$. The ratio computed from the actual
quantities of a subset need not decrease. The freedom to prescribe the two
bounds will give a decreasing ratio in the induction.

For any $r<s<3$, interpolation gives
\begin{equation}\label{eq:budint}
H_s\le U^3 R^{-(3-s)},\quad H_2\le H_r\le V_*^r=U^3 R^{-(3-r)}.
\end{equation}
Both estimates hold on subsets and smaller supports with the same upper
bounds. Choose a fixed $s'$ such that
$$
\max(r,s_{k-1})<s'<s_k,\quad \gamma=s_k-s'>0.
$$
On any set of complexity $B'$ and dimension at most $k-1$ contained in $S$,
\eqref{eq:strict} at $s'$ and \eqref{eq:budint} give the upper bound
$$
(2B')^{b}U^3 R^{-2/k-\gamma},
\quad b=C_{m,k-1}/(s'-s_{k-1}).
$$

Work first with points on one $k$-dimensional Nash cell $V$ as in
Proposition~\ref{prop:cell}, of complexity at most $B$. We use induction on
the number of points of positive weight, with arbitrary $U,V_*$ at each stage
and with the same $V,S$. For bounded $R$ the trivial estimate $U^3$ suffices
after $A$ is fixed, since $R^{2/k}(\log(2+R))^{-A}$ is bounded on every
bounded interval of positive $R$. For a single point the bound
$\E_X(f)\le\min(U^3,V_*^r)$ suffices also for large $R$ because $3-r>2/k$.

Choose $\delta>0$ small enough that
\begin{equation}\label{eq:delta}
k\delta<1,\quad b\delta<\gamma,\quad
(k-1)\delta<s_k-r.
\end{equation}
For large $R$ take $D=\lfloor R^\delta\rfloor$ in
Proposition~\ref{prop:cell}, balancing $Q_3$ and $Q_r$. The boundary and
the first term in \eqref{eq:rec} satisfy
\begin{equation}\label{eq:errors}
\begin{aligned}
\E_{X_0}(f)&\lesssim_{m,k,B,r} D^b U^3 R^{-2/k-\gamma}
\lesssim_{m,k,B,r} U^3R^{-2/k},\\
D^{k-1}H_2&\le D^{k-1}U^3 R^{-(3-r)}\le U^3R^{-2/k}.
\end{aligned}
\end{equation}
In particular, the power gain for the boundary comes from the strict
inequality $s'<s_k$.

\subsection{Contraction of the logarithm}
Set $\lambda=c_m D^{-k}$ with $c_m\ge1$ as in \eqref{eq:balance}.
All nonempty cells have fewer points than $X$ once $\lambda<1$, by
\eqref{eq:balance} for the actual $Q_3(X)$. We may use the bounds
$\lambda U,\lambda V_*$ on every child. Their ratio in \eqref{eq:budget} is
$$
\left(\frac{(\lambda U)^3}{(\lambda V_*)^r}\right)^{1/(3-r)}=\lambda R.
$$
Since $\lambda R\le 2^k c_m R^{1-k\delta}$ for large $R$, we have
$$
\log(2+\lambda R)\le (1-k\delta/2)\log(2+R).
$$
The threshold here is independent of $A$ and $K$.
There are at most $C_mD^k$ cells, so induction yields
\begin{equation}\label{eq:logcells}
\begin{aligned}
D^{2k-2}\sum_i\E_{X_i}(f)
&\le C_m K D^{3k-2}\lambda^{3-2/k} U^3R^{-2/k}
(\log(2+\lambda R))^A\\
&\le C'_m K(1-k\delta/2)^A U^3R^{-2/k}(\log(2+R))^A.
\end{aligned}
\end{equation}
The cancellation is exact since $3k-2=k(3-2/k)$.
Choose $A$ so large that the coefficient $C'_m(1-k\delta/2)^A$
times the prefactor in \eqref{eq:rec} is at most $1/32$. The complexity
of $V$ does not change from a parent to its children. Hence this choice
is uniform throughout the induction. By \eqref{eq:triangle},
\eqref{eq:errors} and \eqref{eq:logcells}, it remains to absorb $K/4$
and a fixed constant into $K$. Increasing $K$ also covers the bounded range
of $R$ and the single-point case.

For a general $S$ use the sign-invariant decomposition in
Lemma~\ref{lem:geometry}. For large $R$ use the preceding estimate on
the cells of dimension $k$ and the estimate at $s'$ on the other cells,
with the original upper bounds throughout. Apply \eqref{eq:triangle}
and take the largest logarithmic exponent needed for the bounded family.
For bounded $R$ use $\E_X(f)\le U^3$ as before. This proves \eqref{eq:budget}.
Taking $U=Q_3(X)$ and $V_*=Q_r(X)$ gives \eqref{eq:profile}.

\section{Consequences and examples}\label{sec:applications}
\subsection{Cardinality bounds and an inverse consequence}
\begin{proof}[Proof of Corollary~\ref{cor:old} and Theorem~\ref{thm:sphere}]
The zero weight is immediate, so assume $f=|w|\ne0$. For $A\in\F_S(X)$ Young's inequality gives
$$
\E_A(f)^{1/2}\le\|f_A\|_1\|f_A\|_2\le\sqrt L\,\|f_A\|_2^2.
$$
Summing over disjoint $A$ yields $Q_2\le\sqrt L\,\|f\|_2^2$.
Also $Q_3=\|f\|_{4/3}^{4/3}\le N^{1/3}\|f\|_2^{4/3}$.
Take these upper bounds as $V_*$ and $U$, respectively. For $r=2$ their
ratio is $R=N/L$. Thus \eqref{eq:budget} gives \eqref{eq:oldw}.
For the power estimate take $s=s_k+\min(\ep,1/k)$ in
\eqref{eq:strict} and bound $H_s\le U^3 R^{-(3-s)}$ by interpolation.
Setting $f=1_X$ gives \eqref{eq:power}, since $R\ge1$.
Part (i) of Theorem~\ref{thm:weighted} gives the one-dimensional estimate.

If $S\subset Z$ and $\Int_F(S\cap F)\ne\varnothing$, each polynomial
defining $Z$ vanishes identically on $F$. This justifies the stated choice
of $L$ for algebraic supports. For $S^d$ we have $L=1$ and fixed complexity,
so \eqref{eq:oldw} with $f=1_X$ gives \eqref{eq:sphere}.
\end{proof}

For $k\ge3$ there is a further endpoint estimate if the $\ell^2$ extension
norms on the affine pieces are controlled.
In particular, on the sphere $\cK_2^{\aff}(X;S^d)=1$, since
the admissible sets are singletons.

\begin{corollary}\label{cor:pp}
For $k\ge3$ we have
\begin{equation}\label{eq:pp}
\cK_{p_k}(X)\lesssim_{m,k,B}
\cK_2^{\aff}(X;S)^{2/k}(\log(2+N))^{A+4-s_k},
\end{equation}
where $A$ is the exponent in \eqref{eq:budget} for $r=2$.
\end{corollary}
\begin{proof}
Write $J=\cK_2^{\aff}(X;S)$, so $1\le J\le N$. For any nonempty $Y\subset X$
of size $n$, \eqref{eq:K} gives $Q_2(1_Y;S)\le J^{1/2}n$.
Using $U=n$ and $V_*=J^{1/2}n$ in \eqref{eq:budget} gives
$$
E(Y)\lesssim_{m,k,B} J^{2/k} n^{s_k}(\log(2+N))^A.
$$
This remains true when $n<J$. Order the coefficients by decreasing modulus
and let $Y_h$ consist of ranks $2^h$ through $\min(2^{h+1}-1,N)$.
Write $a_h$ for the first modulus on $Y_h$. Using \eqref{eq:triangle}
and taking absolute values in the expansion on each block, as in
\cite[Section~3.4]{HP}, we obtain
$$
\E_X(w)^{1/4}\lesssim_{m,k,B}
J^{1/(2k)}(\log(2+N))^{A/4}\sum_h 2^{h/p_k}a_h .
$$
For $h\ge1$, $2^h a_h^{p_k}\le2\sum_{x\in Y_{h-1}}|w_x|^{p_k}$.
Including $h=0$ gives $\sum_h 2^h a_h^{p_k}\le3\|w\|_{p_k}^{p_k}$.
H\"older's inequality over the $O(\log(2+N))$ blocks and $4/p_k=s_k$
prove \eqref{eq:pp}.
\end{proof}

Large energy forces both concentration and additive structure on
one admissible subset. The affine subspace containing that subset
is selected by the argument and need not have a prescribed direction.

\begin{corollary}\label{cor:inverse}
Let $k\ge3$, $0<\eta\le1$ and $E(X)\ge\eta N^3$. There is
$A\in\F_S(X)$ such that
\begin{equation}\label{eq:inverse}
\frac{E(A)}{|A|^2}\ge
c\,\eta^{k/2}(\log(2/\eta))^{-C}N,
\end{equation}
where $c,C>0$ depend only on $m,k,B$. If the right side exceeds one, $A$
lies in a relatively open affine piece of positive dimension.
\end{corollary}
\begin{proof}
Let $P=Q_2(1_X;S)$ and $R=N^3/P^2$. By \eqref{eq:profile},
$\eta\le C_0 R^{-2/k}(\log(2+R))^{A_0}$.
First use $(\log(2+R))^{A_0}\lesssim_{k,A_0}R^{1/k}$ to get
$R\lesssim\eta^{-k}$. Substitution gives
$R\lesssim\eta^{-k/2}(\log(2/\eta))^{kA_0/2}$.
A maximizing family for $P$ has total cardinality at most $N$, so one of
its members satisfies $\sqrt{E(A)}/|A|\ge P/N$.
Squaring gives \eqref{eq:inverse} since $P^2/N^2=N/R$.
The last assertion follows because a singleton gives ratio one.
\end{proof}

In particular $|A|$ is at least the right side of \eqref{eq:inverse}, since
$E(A)\le |A|^3$. Also $E(A)/|A|^3$ is bounded below by the same right
side divided by $N$.

\subsection{Many points on a line need not give high energy}\label{sub:fibers}
Let $k\ge3$ and take the cylinder
$$
S=\{(u,|u|^2,t):u\in\R^{k-1},\ t\in\R\}\subset\R^{k+1}.
$$
Every positive-dimensional affine subspace in $S$ is a vertical line.
Indeed, on any line in $S$ the quadratic coefficient in the squared norm
of the first $k-1$ coordinates must vanish.

\begin{example}\label{ex:sparse}
Take any finite set $Y$ on the base paraboloid.
Over each $y\in Y$ choose heights $t_1,\ldots,t_h$ for which
the sums $t_i+t_j$, $1\le i\le j\le h$, are pairwise distinct.
For example, take $t_i=2^i$.
The choice of heights can depend on $y$. Let $X$ be
the resulting set. For each nonempty subset $A$ of one fiber,
$$
\E_A(w)=2\|w_A\|_2^4-\sum_{x\in A}|w_x|^4.
$$
In fact, the two matchings of a pair account for all solutions and coincide
only on the diagonal. Hence $\cK_p^{\aff}(X;S)\le2$ for $p\le2$ and
$Q_2(w;S)\le\sqrt2\|w\|_2^2$. Theorem~\ref{thm:test} gives a uniform
extension bound for $1\le p<p_k$. For $w\ne0$, formula \eqref{eq:budget} with
$U=N^{1/3}\|w\|_2^{4/3}$ and $V_*=\sqrt2\|w\|_2^2$ gives
$$
\E_X(w)\lesssim_k N^{1-2/k}(\log(2+N))^{A_k}\|w\|_2^4 .
$$
The cardinality parameter in \eqref{eq:oldw} is $h$ on every occupied
fiber. This example allows $h$ to grow as a power of $N$.
\end{example}

\begin{example}\label{ex:heavy}
On a single fiber take $h=\lfloor n^{2/3}\rfloor$ consecutive integer heights.
On each of $n$ other fibers take a single point. For the resulting $N=n+h$
points, $Q_2(1_X;S)$ is between $N$ and $n+h^{3/2}$, by the bound
$E(A)\le |A|^3$ on the exceptional fiber. Thus $Q_2(1_X;S)\sim N$ and
\eqref{eq:profile} gives the same power as on a segment-free set.
The maximum of $E(A)/|A|^2$ over the affine pieces is of order $h$,
as is $L_S(X)$. The sum over disjoint sets distinguishes this example
from one in which every fiber is a long progression.
\end{example}

\subsection{Range of the testing theorem and lower bounds}\label{sub:sharp}
For $k\ge2$ let $X_M$ be the lift of $\{1,\ldots,M\}^k$ to the elliptic
paraboloid $z=|u|^2$. Then $N=M^k$ and $|X_M+X_M|\lesssim_k M^{k+2}$,
by counting the possible values in each coordinate. Consequently
\begin{equation}\label{eq:grid}
E(X_M)\ge\frac{N^4}{|X_M+X_M|}\gtrsim_k N^{3-2/k}.
\end{equation}
This familiar construction appears also in \cite[Section~7.2]{HV} and
\cite[Section~1.1]{HP}. Since the paraboloid contains no line segment,
$\cK_p^{\aff}=1$, whereas $\cK_p(X_M)\gtrsim_k N^{s_k-4/p}$.
This proves the last assertion of Theorem~\ref{thm:test}.
The example establishes sharpness of the power for the full class of
segment-free supports. It does not establish sharpness on a sphere.

For $k=2$ a logarithmic divergence occurs even at $p=p_2=2$.
We give the primitive-vector count following
\cite[Section~9.2]{HP}.
For an integer $q\ge1$ there are at least
$(1-\sum_{d=2}^{\infty}d^{-2})q^2$ coprime pairs in $[1,q]^2$,
by counting pairs divisible by a common $d\ge2$. Removing $[1,q/2]^2$
still leaves $\gtrsim q^2$ such pairs, since $\sum_{d=2}^{\infty}d^{-2}<3/4$.
For each dyadic $q\le M/40$, take these primitive vectors $v=(a,b)$ and
$v^\perp=(-b,a)$. Choose a lattice point $z$ in the middle third of the
square and integers $1\le l,h\le M/(10q)$. The four points
$$
z,\quad z+lv,\quad z+hv^\perp,\quad z+lv+hv^\perp
$$
belong to the square. Their opposite pairs have equal sums after lifting,
since $v\cdot v^\perp=0$. The ordered vertices determine $z,v,l,h$ and $q$.
Each scale thus contributes $\gtrsim M^4$ solutions, giving
$E(X_M)\gtrsim N^2\log N$ for large $M$.

If $S$ contains a segment, it contains an arithmetic progression of length
$N$ for every $N$. The multiplicities of its differences give
$$
E(X)=N^2+2\sum_{h=1}^{N-1}(N-h)^2=(2N^3+N)/3.
$$
Taking $L=N$ shows that the exponent $2/k$ in the unweighted version
of \eqref{eq:oldw} cannot be reduced with the power of $N$ fixed.
This tests the extreme case of the concentration parameter.

Finally, controlling only lines is insufficient in dimensions $k\ge3$.
By Pach \cite[Theorem~2]{Pach} there are planar sets $P$ of $N$ points
with no three collinear and at most $N\exp(C\sqrt{\log N})$ distinct
midpoints of pairs of distinct points. Including diagonal sums gives
$|P+P|\le N+N\exp(C\sqrt{\log N})$. The argument in \eqref{eq:grid}
yields $E(P)\ge c N^3\exp(-C\sqrt{\log N})$.
See also Mansfield and Passant \cite[Section~5.2]{MP}.
The smooth irreducible quadratic hypersurface $z=x_1^2$ in $\R^{k+1}$
contains a two-plane in $x_1=z=0$. Embedding $P$ affinely in that plane
preserves its energy and its noncollinear triples. Thus every line contains
at most two selected points, while the energy is $N^{3-o(1)}$.

\medskip
\noindent\textbf{AI disclosure.} The author used ChatGPT and Codex to explore proof strategies and
assist in drafting and checking parts of the mathematical arguments. After reviewing and verifying
the arguments in the final manuscript, the author takes full responsibility for its contents.

\end{document}